\documentclass[11pt,reqno]{amsart}
\usepackage[hmargin=1.08in,vmargin=1.02in]{geometry}
\usepackage{amssymb}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,67,103}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={A weight-four counterexample to the local congruence conjecture of Conti and Gräf},pdfauthor={Roy van Rijn}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\LL}{\mathcal L}
\newcommand{\M}{\mathcal M}
\newcommand{\Sfr}{\mathfrak S}
\newcommand{\st}{\mathrm{st}}
\DeclareMathOperator{\Fil}{Fil}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\title[Opposite signs in weight four]{A weight-four counterexample to the local\\
congruence conjecture of Conti and Gr\"af}
\author{Roy van Rijn}
\begin{document}
\begin{abstract}
At \(p=5\) and weight four, the parameters \(1/3125\) and \(-1/3125\)
with opposite signs satisfy the hypotheses of Conti and Gr\"af's local
Conjecture~2.1. In the standard semistable normalization the predicted
congruence is modulo \(15625\). The Galois traces agree modulo \(5\)
and already differ modulo \(25\). We give two proofs of exact depth
one for every \(p\ge5\) in weight four when both parameters have
negative valuation. The global conjecture on modular twins is separate.
\end{abstract}
\maketitle

\section{The local prediction}
How much congruence does exact cancellation of two $\LL$-invariants
force when the signs are opposite? Write $G=G_{\Q_p}$, normalize
$v(p)=1$ and set $v(0)=+\infty$. Conti and Gr\"af
\cite[Definition~1.6 and Conjecture~2.1]{CG} take $L,L'\in\Q_p$ with
\begin{equation}\label{tests}
 v(L),v(L')<-C_{p,k},\qquad v(L+L')\ge-C_{p,k},\qquad
 C_{p,k}=\left\lfloor\log_p\frac{k-2}{p-1}\right\rfloor+5 .
\end{equation}
They predict congruence of $V_{k,L,1}$ and $V_{k,L',-1}$ modulo
$p^{1-v(L)}$. We use their two notions of congruence
\cite[Definitions~1.3 and 1.4]{CG}. Trace congruence modulo $p^n$
means equality of traces modulo $p^n$ on every $g\in G$.
Physical congruence means that some $G$-stable $\Z_p$-lattices have
isomorphic reductions modulo $p^n$. In either case depth is the
supremum of the integers $n\ge0$ for which congruence holds.

\begin{theorem}\label{main}
Let $p\ge5$ and $k=4$. In the semistable normalization
\eqref{module}, if $L,L'\in\Q_p$ have negative valuation, then
$V_+(L)$ and $V_-(L')$ have trace and physical depth exactly one.
\end{theorem}

For $p=5$ we have $C_{5,4}=\lfloor\log_5(1/2)\rfloor+5=4$.
Take
\[
 L=5^{-5}=1/3125,\qquad L'=-5^{-5}.
\]
Both valuations are $-5<-4$ and $v(L+L')=+\infty$.
Thus Conjecture~2.1 predicts at least six digits, or congruence
modulo $5^6=15625$. The theorem rules out even two digits.
In fact $C_{p,4}=4$ for every $p\ge5$, since $1/p<2/(p-1)<1$.

The first digit comes from an induced residual representation on
which the unramified quadratic twist has no effect. The next digit
detects the sign. We show in two ways that a congruence modulo $25$
would force $30\equiv-30\pmod{25}$ for the Frobenius actions.

The local statement concerns \emph{every} pair satisfying \eqref{tests}.
The global Conjecture~1.9 of \cite{CG} starts with an admissible
newform of weight $k$ and level $\Gamma_0(p)$ with $p$ split completely
in its Hecke field. It asks for a unique opposite-sign twin with
cancellation and congruent spherical Hecke eigensystems. Restricting
a global trace congruence gives a local one for those twins. Our
locally specified pair supplies no counterexample to Conjecture~1.9.

\section{Conventions and the obstruction}

For $s=\pm1$ write $V_s(L)$ for the representation with
$D_{\st}^*(V_s(L))=D_{\st}(V_s(L)^\vee)=D_s(L)$, where
\begin{equation}\label{module}
 \varphi=s\diag(p^2,p),\qquad Ne_1=e_2,\quad Ne_2=0,\qquad
 \Fil^i D_s(L)=\Q_p(e_1+L e_2)\quad(1\le i\le3).
\end{equation}
The filtration is full through degree zero and zero from degree four.
The Hodge and Newton totals are both three. The only proper nonzero
$(\varphi,N)$-stable subspace is $\Q_p e_2$, with Hodge number zero
and Newton number one. This gives a weakly admissible module and a
semistable noncrystalline representation over $\Q_p$.

\smallskip
\noindent\textit{Reading the signs in version 1.}
Conti and Gr\"af \cite[\S1.2, pp.~4--5]{CG} take the dual of the
representation attached to the module, as in our $D_{\st}^*$ convention.
Their finite display prints $\varepsilon\varpi^{k-2}$ twice, with
$\varpi^2=p$. A scalar Frobenius is incompatible with
$N\varphi=p\varphi N$ for $N\ne0$, and its Newton total would be $k-2$.
Keeping the second entry forces the first to be
$\varepsilon\varpi^k$. This gives \eqref{module} with $s=\varepsilon$,
as in the classification they cite \cite[Example~3.1.2.2(iv)]{BM}
and, for $s=1$, \cite[(1.1)]{BLL}. The twist of \cite[\S2.1]{CG}
by the unramified quadratic character negates both eigenvalues and
keeps $L$ fixed. In the basis $e_1,L e_2$ only the monodromy
coefficient $1/L$ varies. Thus at infinity one must also restore
the sign omitted in the second display of \cite[p.~5]{CG}.

Breuil and M\'ezard's covariant realization \cite[Corollary~3.1.2.1(ii)]{BM}
gives the same representation here. Indeed $\bigwedge^2 D_s(L)$ has
Frobenius $p^3$ and filtration jump three, so the determinant pairing
identifies $D_s(L)^\vee$ with $D_s(L)$ tensored by the inverse determinant
line. Thus a filtered $(\varphi,N)$-map $D_s(L)\to B_{\st}$ is
equivalently an element of $\Fil^3(B_{\st}\otimes D_s(L))$ with
$\varphi=p^3$ and $N=0$.

For modular labels, \cite[\S4.3.3]{BM} gives
$s=\mu=p/a_p=-\varepsilon(f)$ by \cite[\S1.1]{CG}, and their line
coordinate is the negative of Mazur's invariant. Exchanging both sign
labels twists both representations by the same character. Negating
both parameters preserves \eqref{tests} and interchanges our two
numerical values. Either convention therefore gives depth one.

\smallskip
The obstruction is the signed number
\begin{equation}\label{a}
                  a_s=s\,p(p+1).
\end{equation}
It is the trace of \emph{module} Frobenius. At the ramified prime
we cannot use it as the trace of a Galois element. Our first proof
recovers it from a lattice restricted to a tower of radical extensions.
The second reads it on a rank-one quotient of a torsion Breuil module.
Both proofs use the following elementary observation.

\begin{lemma}\label{traces}
For two stable rank-two lattices with absolutely irreducible reductions
modulo $p$, trace congruence modulo $p^n$ implies that these lattices
are isomorphic modulo $p^n$.
\end{lemma}
\begin{proof}
For $n\ge1$ put $R=\Z/p^n\Z$. Both maps $R[G]\to M_2(R)$ are onto, by density
modulo $p$ and Nakayama's lemma. For either map $\rho$, an element $x$
is in its kernel exactly when $\tr\rho(xy)=0$ for all $y\in R[G]$,
by the perfect matrix trace pairing. Equal traces give equal kernels,
hence an $R$-algebra automorphism of $M_2(R)$ carrying one map to the
other. It is inner. The images of the diagonal matrix units split $R^2$
into two isomorphic free lines, and the off-diagonal units transport a
basis of one to a basis of the other.
\end{proof}

\section{First proof via the root tower}

Apply Breuil and M\'ezard \cite[Theorem~4.2.4.7(iii)]{BM} to both
parameters. Here $4<p$ and $v(L),v(L')<2-k/2=0$. This is precisely the small-weight case
credited to them after \cite[Theorem~1.1]{BLL}. Over $\overline{\F}_p$
the residual representation is induced from the unramified quadratic
extension, with inertia characters $\omega_2^3,\omega_2^{3p}$ for a
fundamental character $\omega_2$ of level two. These are distinct
since $p+1\nmid3$, and Frobenius exchanges them. Thus the reduction
is absolutely irreducible.

The inducing character is independent of
$L$ for fixed sign, and the quadratic twist is trivial on the inducing
subgroup. The traces therefore agree modulo $p$, giving physical
congruence by Lemma~\ref{traces}.

Suppose the traces agree modulo $p^2$. By Lemma~\ref{traces} the
lattice reductions are isomorphic, hence remain so on
$G_\infty=\operatorname{Gal}(\overline{\Q}_p/
\Q_p(p^{1/p^\infty}))$, using compatible roots.
By Kisin's theorem as stated in \cite[Theorem~5.4.1]{Liu}, each
restricted lattice has a finite free module $\mathfrak M$ over
$\Sfr=\Z_p[[u]]$ with $\varphi(u)=u^p$ and height at most three.
Thus $(u-p)^3$ kills the cokernel of linearized Frobenius.
The quotient $\mathfrak M/p^2$ realizes the restricted lattice
modulo $p^2$ by the construction at the start of \cite[\S6]{Liu}
applied to multiplication by $p^2$. Liu's torsion comparison
\cite[Theorem~2.4.2 and Corollary~4.2.5(2)]{Liu} has loss zero here,
since $er=1\cdot3<p-1$. Consequently the two free
$\Sfr/p^2$-modules are isomorphic with Frobenius.

At $u=0$ Frobenius becomes linear over $\Z_p$. Its trace on
$\mathfrak M/u\mathfrak M$ is $a_s$ of \eqref{a}. Indeed the comparison following
\cite[Theorem~5.4.1]{Liu}, with \cite[\S\S5.2--5.3]{Liu}, identifies
\[
 S[1/p]\otimes_{\varphi,\Sfr}\mathfrak M
       \simeq S[1/p]\otimes_{\Q_p} D_s(L)
\]
with Frobenius, where $S$ is the completed divided power ring below.
The rational identification is independent of the lattice by
\cite[Corollary~4.2.6]{Liu}, since any two lattices are commensurable.
Evaluation at zero commutes with Frobenius and its coefficient twist
on $\Z_p$ is trivial. Thus the rational trace computes the integral
one. Reducing the latter modulo $p^2$ would give
$a_+\equiv a_-\pmod{p^2}$, impossible since
$v(2p(p+1))=1$. At five the two traces are $30$ and $-30$.
This proves Theorem~\ref{main}. \qed

\section{Second proof via a filtered quotient}

We construct the lattices explicitly. This proof uses neither the
root tower nor the semistable reduction table. We use the small-weight
theory of \cite[\S3.2]{BM} over $\Z_p$, valid up to $k=p-1$.
A strongly divisible lattice $\M$ in the filtered module over $S[1/p]$
gives a stable lattice $T$ in $V_s(L)$, and $T/p^nT$ is the realization
of $\M/p^n\M$ \cite[Corollary~3.2.2.3(i) and Lemma~3.2.3.1]{BM}.
The functor on the \emph{torsion} modules is fully faithful
\cite[Lemma~3.2.2.1(iii)]{BM}. Thus a Galois isomorphism modulo $p^2$
would preserve the filtration and the divided Frobenius.

\subsection*{An integral basis}
Write $E=u-p$. The ring $S$ consists of $\sum_{j\ge0} b_j E^j/j!$
with $b_j\in\Z_p$ tending to zero. Write $F^iS$ for expansions
starting in degree $i$. Use $\varphi(u)=u^p$, $N_S=-u\,d/du$ and
the tensor product operators on $S[1/p]\otimes D_s(L)$. We have
$\varphi(F^3S)\subset p^3 S$ and $c=\varphi(E)/p$ is a unit.
Put $t=1/L\in p\Z_p$, $b=L e_2$ and
\[
 x=e_1+b,\qquad y=p^{-3}\varphi(x),\qquad
 z=Nx=t b=\frac{t}{1-p}(s p^2y-px).
\]
Then $\varphi y=-x+a_s y$, $Ny=s z/p$ and $\varphi z=spz$.
In particular $\M=Sx+Sy$ is stable under both operators.
Set
\[
 \ell=E/p-E^2/(2p^2),\qquad w=x+\ell z.
\]
Since $z\in p^2\M$, $w$ is integral. Its $x$ coefficient is a unit,
as its constant term in $E$ is one and positive divided powers lie
in the maximal ideal of $S$. We claim
\begin{equation}\label{fil}
             F^3\M=S w+(F^3S)\M .
\end{equation}
Indeed, by the recursion in \cite[\S3.2.3]{BM}, a vector $f$ belongs
to the rational third filtration step precisely when $f,Nf,N^2f$
at $u=p$ all lie in $\Q_p x$. Since $Nw=(E^2/p^2)z$, $w$ passes
these tests. In the basis $w,y$ the tests on the remaining multiple
of $y$ successively kill its first three Taylor coefficients, as
$N_SE$ at $p$ equals $-p$. Intersecting with $\M$ gives \eqref{fil}
and saturation. The recursion also gives
$F^1S\,N(F^3\M)\subset F^3\M$.

On $F^3\M$ write $\varphi_3=p^{-3}\varphi$. Since
$\varphi(\ell)=c-c^2/2$, we obtain
\begin{equation}\label{images}
 q=\frac{t\varphi(\ell)}{1-p}\in pS,\qquad
 Y=\varphi_3(w)=(1+q)y-\frac{s q}{p}x,\qquad
 \varphi_3(E^3y)=c^3(-x+a_s y).
\end{equation}
The two images generate $\M$, since after removing $c^3$ their
determinant is $1+q-s q a_s/p=1-pq$. Divisibility on $(F^3S)\M$
follows from that on $F^3S$. This verifies strong divisibility.

\subsection*{The common reduction}
Since $1+q$ is a unit, \eqref{images} gives a basis $x,Y$. Modulo $p$, $w$ is $A x$ with
$A=1-pt\ell/(1-p)$, a unit with $\varphi(A)\equiv1\pmod p$.
Hence the filtered part is generated by $x$ and $(F^3S)\M$ modulo $p$,
and $\varphi_3(x)=Y$ there. Also
\[
 \varphi x\equiv0,\qquad \varphi Y\equiv-x,\qquad Nx\equiv NY\equiv0
 \pmod{p\M}.
\]
Indeed $Y=y+q(y-sx/p)$ with $\varphi(y-sx/p)=-x+s p y$ and
$N(y-sx/p)=0$. Although $y-sx/p$ has a denominator, $N_S q\in p^2S$
by $N_S\varphi(\ell)=p\varphi(-1+E^2/p^2)$.
The remaining values follow from
$\varphi_3(fm)=(\varphi(f)/p^3)\varphi(m)$ for $f\in F^3S$, $m\in\M$.
These are exactly the data of the simple crystalline reduction in
the proof of \cite[Proposition~4.1.1(ii)]{BM} with $k=4$ and $\nu=0$.
Its inertia exponents $3,3p$ give absolute irreducibility as above.
This proves congruence modulo $p$ for our lattices.

\subsection*{Where the second digit differs}
Ordinary Frobenius is recoverable on $\M/p^2\M$ by
$\varphi(m)=c^{-3}\varphi_3(E^3m)$. Specialize this torsion module
along $S\to\Z/p^2\Z$ given by $u=0$. This commutes with
Frobenius and makes it linear. Under this specialization $F^3S$
vanishes, since $j-v_p(j!)\ge3$ for $j\ge3$.
Also $\ell(0)=-3/2$ and $z\in p^2\M$, so \eqref{fil} maps to the
line generated by $x$. Frobenius kills that line modulo $p^2$.
We obtain the free rank-one quotient
\[
 \frac{\M\otimes_{S,\,u\mapsto0}\Z/p^2\Z}{\operatorname{im}(F^3\M)}
    =(\Z/p^2\Z)\cdot[y],\qquad \varphi[y]=a_s[y],
\]
where $[y]$ denotes the class of $y$.
This construction is preserved by every isomorphism of the torsion
modules. At $p=5$ the scalars are $5$ and $20$ in $\Z/25\Z$.
For every $p\ge5$ they differ by a nonzero multiple of $p$ modulo
$p^2$. Full faithfulness excludes a Galois isomorphism of these
lattices modulo $p^2$, and Lemma~\ref{traces} excludes trace congruence.
Physical congruence for any lattices would imply trace congruence.
This completes the second proof. \qed

\medskip
\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.

\end{document}